\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Rota's basis conjecture with a linear bound on the excess of parallel classes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Rainbow bases with few extra parallel classes]{Rota's basis conjecture with a linear bound on the excess of parallel classes}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Let \(B_1,\ldots,B_n\) be bases of a rank \(n\) matroid. For all
sufficiently large \(n\), if their union meets at most
\((1+10^{-6})n\) parallel classes, then one can permute the elements
of each basis so that every column is a basis. The argument first
chooses the sets of parallel classes required in the columns. We reserve a small group of columns for the classes of lowest multiplicity. This leaves a permutation problem for the other
infrequent classes and a dense triangle decomposition for the frequent
ones.
\end{abstract}
\maketitle

\section{Introduction}

If the union of \(n\) bases of a rank \(n\) matroid meets only \(n\)
parallel classes, each basis contains a representative of each class.
Writing the classes in cyclic order and shifting each successive row
by one place solves Rota's basis conjecture for these bases. Even a
few extra classes change this argument. A class occurring in just one
row must go into precisely the column that requests it, and several
such classes may come from the same row.

\begin{theorem}\label{main}
There exists \(n_0\) such that for \(n\ge n_0\) the following holds.
Let \(B_1,\ldots,B_n\) be bases of a finite matroid of rank \(n\).
If their union meets at most \(n+10^{-6}n\) parallel classes, there is
an \(n\times n\) array with these bases as rows and a basis in each
column.
\end{theorem}

All occurrences are distinguished, including repeated occurrences of
the same element. The conclusion uses every occurrence exactly once.
For comparison, McGuinness~\cite[Theorem 1.2]{McG} obtained
\(n-k^3\) disjoint rainbow bases on a ground set of size \(n+k\).
For arbitrary inputs Montgomery and Sauermann~\cite{MS} give
asymptotically sharp packing and covering bounds. Here the bound on the number of parallel classes gives all \(n\) bases.

We work on the simplification of the restriction to the given bases.
Call its elements \emph{symbols}, write \(D\) for the symbol set, and
let \(\mu_e\) be the number of rows containing symbol \(e\).
Each row contains any given symbol at most once. A choice of symbol
in a row thus specifies an actual occurrence. Write \(M\) for this
simple matroid. We prove the following stronger statement.

\begin{theorem}\label{freq}
For sufficiently large \(n\) the conclusion of Theorem~\ref{main}
holds if at most \(10^{-4}n\) symbols have \(\mu_e<0.99n\).
\end{theorem}

Indeed, if \(|D|=n+k\), then
\(\sum_{e\in D}(n-\mu_e)=nk\). Each symbol counted in
Theorem~\ref{freq} contributes more than \(0.01n\), which gives the
implication.

Think of the problem as filling an array from two sets of instructions.
Row \(i\) specifies its input symbols. We may design the column
instructions, provided that each is a basis and together they have the
same symbol counts as the rows. We will concentrate every symbol of
multiplicity less than 100 in a set of about \(n/50\) columns, with at
most one such symbol per column. A second requirement, important when
we fill the array, is that each other infrequent symbol should have
only a small fraction of its requests in those columns.

\section{Choosing the column bases}

Let \(H=\{e:\mu_e<0.99n\}\), \(h=|H|\le10^{-4}n\),
\(S=\{e:\mu_e<100\}\) and \(z=\sum_{e\in S}\mu_e\le0.01n\).
Call the symbols in \(S\) rare, those in \(H\setminus S\) intermediate,
and the others frequent. Assume \(n\) is large enough that \(S\subset H\).
Set \(t=\lfloor0.02n\rfloor\), so \(0.019n\le t\le0.02n\).

\begin{lemma}\label{reserve}
The occurrences can be partitioned into \(n\) bases \(C_j\) of
the parallel extension, with the following properties.
\begin{enumerate}
\item All rare symbols occur in \(C_1,\ldots,C_t\), at most one
in each.
\item For \(e\notin S\) at most \(0.03\mu_e+1\) of the first
\(t\) bases contain \(e\).
\item For every column \(j\),
\[
 \kappa_j=\sum_{e\in C_j\cap(H\setminus S)}\frac1{\mu_e}
 \le 0.0155 .
\]
\end{enumerate}
Here and below \(C_j\) denotes its symbol set when used in a set
operation on \(D\).
\end{lemma}

\begin{proof}
\emph{Fractional separation.}
The vector \(x=\mu/n\) is in the base polytope \(P(M)\), being
the average of the input basis vectors. There is a random basis
\(B\) with inclusion probabilities \(x_e\) and
\[
 \Pr(e,f\in B)\le x_ex_f\qquad(e\ne f).
\]
For completeness, start at \(x\). In the minimal face containing
the current point, choose a direction parallel to an edge if the
face has positive dimension. Edges of a matroid base polytope are
parallel to coordinate differences~\cite{Sch}. Move to one of the
two endpoints of the chord in this direction, choosing probabilities
that preserve the point in expectation. Each coordinate product for
distinct indices is concave or affine on the chord. The dimension
of the minimal face decreases, so iteration gives the claim.

Write \(\tau=t/n\). Mark every sampled basis meeting \(S\).
The probability of doing so is \(\alpha\le z/n\le\tau\).
Independently mark each remaining outcome with conditional probability
\((\tau-\alpha)/(1-\alpha)\le\tau\). For the vector
\(y_e=n\Pr(e\in B,\ B\text{ marked})\) we have
\[
 y\in tP(M),\qquad \mu-y\in(n-t)P(M),\qquad y_s=\mu_s\quad(s\in S).
\]
For \(e\notin S\) the pair bound gives
\[
 y_e\le n\left(\tau x_e+\sum_{s\in S}x_ex_s\right)
       \le 0.03\mu_e .
\]

\emph{Simultaneous rounding.}
Form the parallel extension of \(M\) on the set \(U\) of all labelled
occurrences. Write \(P_a\) for the base polytope of the union of
\(a\) copies of this extension.
The union has rank \(an\) for \(1\le a\le n\), by the input bases.
Lift \(y\) to a vector \(p\) on \(U\) by putting \(\lfloor y_e\rfloor\)
ones, at most one nonzero fractional entry and then zeros on the copies
of each \(e\).

For every \(Y\subseteq U\), with \(\pi Y\) its symbol set,
\(p(Y)\le y(\pi Y)\le t r_M(\pi Y)\). Thus for \(Y\subseteq X\)
we have \(p(X)\le t r_M(\pi Y)+|X\setminus Y|\). Minimizing over
\(Y\) gives the union rank bound by the matroid union theorem.
As \(p(U)=tn\), this proves \(p\in P_t\).
The same argument gives \(\mathbf 1-p\in P_{n-t}\).

Consequently \(p\) is a common base point of the first union matroid
and the dual of the second. The intersection of their base polytopes
is integral by Edmonds' matroid intersection theorem~\cite{Sch}.
Fixing all coordinates on which \(p\) equals zero or one gives a
nonempty face, so it contains a common basis vector. This splits \(U\)
into two sets decomposable into \(t\) and \(n-t\) bases. The first set
contains between \(\lfloor y_e\rfloor\) and \(\lceil y_e\rceil\)
copies of every symbol \(e\).

\emph{Balancing the columns.}
Give each occurrence weight one if rare, \(100/\mu_e\) if
intermediate, and zero otherwise. In each of the two sets separately,
apply weighted equitability~\cite[Theorem 1]{BLRT}. The bases can
be chosen so that the weight of each is at most the mean plus one.
In the first set the mean is at most
\[
 \frac{z+3h+h}{t}
 \le\frac{0.01+0.0004}{0.019}<0.548 .
\]
Here \(3h\) bounds the contribution from \(0.03\mu_e\), and \(h\)
pays for rounding up. In the second set the mean is at most
\(100h/(n-t)<0.011\). Thus every column has weight below \(1.55\).
This gives the first and third assertions. The second already follows
from the rounding.
\end{proof}

\section{Filling the infrequent symbols}

For \(e\in D\) let \(I_e\) be its input rows and \(J_e\) its prescribed
columns. Both have size \(\mu_e\). We want a bijection
\(I_e\to J_e\) for every symbol, with no cell used twice.
The column partition in Lemma~\ref{reserve} specifies only symbol
sets. We are free to assign the original occurrences of a given
symbol to those columns.

Assign arbitrary bijections for the rare symbols. These assignments
are disjoint since at most one rare symbol occurs in any column.
For each intermediate \(e\) choose an independent uniform bijection
\(\sigma_e:I_e\to J_e\). We forbid two kinds of events.
\begin{enumerate}
\item \(\sigma_e(i)=j\) for a cell already occupied by a rare symbol,
\item \(\sigma_e(i)=\sigma_f(i)=j\) for distinct intermediate
symbols \(e,f\) requesting the same cell.
\end{enumerate}
In the second case take each unordered pair once. The respective
probabilities are \(1/\mu_e\) and \(1/(\mu_e\mu_f)\).

\begin{lemma}\label{inter}
The intermediate bijections can be chosen to avoid all forbidden events.
\end{lemma}
\begin{proof}
Use the permutation form of the lopsided local lemma as stated in
Harris and Srinivasan~\cite[Theorem 1.1]{HS}. Events are joined
when they use the same domain index or the same range index in
the same bijection. We bound the sum of probabilities incident
to any one index. Put \(\delta=0.0155\).

At a fixed domain index \((e,i)\) the sum from events of the
second kind is at most
\(\mu_e^{-1}\sum_{j\in J_e}\kappa_j\le\delta\).
At a fixed range index \((e,j)\) the corresponding sum is at most
\[
 \sum_{\substack{f\in C_j\cap(H\setminus S)\\f\ne e}}
       \frac{|I_e\cap I_f|}{\mu_e\mu_f}\le\kappa_j .
\]
For events of the first kind, a given domain index can be blocked
only at columns in \(J_e\cap\{1,\ldots,t\}\). Their total probability
is at most \(0.03+1/\mu_e\le0.04\), regardless of how many rare
symbols occur in row \(i\). At a range index the sum is at most
\(1/\mu_e\) since a column has at most one rare symbol.

Assign \(x_A=2\Pr(A)\) to each forbidden event \(A\). An event uses
at most four indices, so the sum of neighbouring \(x\)'s is at most
\(8(\delta+0.04)=0.444\), even if we include the event itself.
The product of the neighbouring \(1-x\)'s is therefore greater
than \(1/2\). This is the required local lemma inequality.
\end{proof}

\section{A dense triangle decomposition}

Let \(k=|D|-n\). Since the \(n+k-h\) frequent symbols each
occur in at least \(0.99n\) rows, \(0\le k\le0.010203n\).
Form a tripartite graph on the rows, columns and frequent symbols.
A vacant cell gives a row--column edge. Each unfilled request
gives an edge to the requested symbol. At every vertex the
degrees into the other two parts agree. A triangle fills one
cell and meets both requests.

We reduce all three parts to size \(q=\min(n,n+k-h)\). To remove
a vertex from an oversized part, match its two neighbourhoods to
one another, take the resulting triangles and delete their edges.
This preserves local balance. At a surviving vertex the common
degree drops by at most one, and only when the removed vertex
belongs to another part.

Initially the rows and columns have degree at least \(n-h\)
into each opposite part, and the symbols have degree at least
\(0.99n\). If \(k\ge h\) we remove \(k-h\) symbols. Otherwise
we remove \(h-k\) rows and as many columns. In either case the
degrees stay above \(0.98n\), while each part has size at most
\(1.011n\). Thus the two neighbourhoods to be matched have
the same size \(t>0.98n\), and each vertex misses fewer than
\(0.031n<t/2\) possible partners. Hall's theorem gives the matching.

The remaining graph is locally balanced, with parts of size
\(q\ge n-h\) and partite minimum degree at least \(0.98q\).

Barber, K\"uhn, Lo, Osthus and Taylor~\cite[Theorem 1.2(i)]{BKLOT}
give a triangle decomposition for all sufficiently large \(q\),
with \(\varepsilon=1/50\), since \(24/25+1/50=0.98\). Together with the triangles already chosen,
this fills every vacancy. Each row uses every prescribed symbol
once, and every column realizes the basis chosen for it. Replacing
a symbol in its row by the corresponding original occurrence completes
the proof of Theorem~\ref{freq}.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}